\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.5cm]{geometry}
\usepackage{xcolor,framed}
\usepackage{array,booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds,calc}
\usepackage{pgfplots}
\pgfplotsset{compat=1.17, illustration/.style={
  width=7.6cm, height=5.6cm, axis lines=left, axis line style={black!45,-}, tick style={black!45},
  grid=major, major grid style={black!10, line width=.4pt}, scaled ticks=false,
  tick label style={font=\footnotesize, /pgf/number format/fixed}, label style={font=\small}, title style={font=\small},
  legend style={draw=none, fill=none, font=\footnotesize}, legend cell align=left}}
\definecolor{seriesone}{HTML}{257DE0}
\definecolor{seriestwo}{HTML}{F47230}
\definecolor{seriesthree}{HTML}{00B894}
\tikzset{series/.style={line width=1.1pt, line join=round, line cap=round}, reference/.style={black!60, line width=.8pt, dash pattern=on 4pt off 2.7pt}}
\usepackage{hyperref}

\definecolor{linkcolor}{HTML}{0F4F9E}
\hypersetup{
  colorlinks=true, linkcolor=linkcolor, citecolor=linkcolor, urlcolor=linkcolor,
  pdfauthor={Adrien Portier},
  pdftitle={Sharpness of the Worst-Case Value-at-Risk Bound for Large Portfolios without Monotone Densities}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]
\newtheorem{example}{Example}[section]
\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]
\numberwithin{equation}{section}

\newcommand{\oointerval}[2]{\mathopen{]}#1,#2\mathclose{[}}
\newcommand{\cointerval}[2]{\mathopen{[}#1,#2\mathclose{[}}
\newcommand{\ocinterval}[2]{\mathopen{]}#1,#2\mathclose{]}}
\newcommand{\PP}{\mathrm{P}}
\newcommand{\EE}{\mathrm{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\defeq}{\triangleq}

\newcommand{\eps}{\varepsilon}

\newenvironment{mainresult}
  {%
   \MakeFramed{\advance\hsize-\width\FrameRestore}}
  {\endMakeFramed}

\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\VaR}{\operatorname{VaR}}
\newcommand{\ES}{\operatorname{ES}}

\title{Sharpness of the Worst-Case Value-at-Risk Bound\\ for Large Portfolios without Monotone Densities}
\author{Adrien Portier\thanks{Email: \href{mailto:portier.adrien@outlook.com}{portier.adrien@outlook.com}.}\\[2pt]\small Master's student in Actuarial Science, UCLouvain, Belgium}
\date{January 2027}

\begin{document}

\maketitle

\begin{abstract}
We study the worst-case Value-at-Risk of an aggregate loss $X_1+\dots+X_n$ when the marginal distributions of the risks are fixed and their dependence structure is unknown. The convolution bound of Blanchet, Lam, Liu, and Wang (2025) is an explicit upper bound, valid for arbitrary marginal distributions. It is known to be attained when the tail densities above the individual Values-at-Risk are decreasing, but it need not be attained in general. We prove that it is attained for every sufficiently large portfolio of unbounded risks, without any condition on the shape of the tail densities. It suffices that the densities are uniformly bounded below immediately above the individual Values-at-Risk, that the tails are uniformly integrable, and that the densities satisfy a mild regularity condition far in the tail. The portfolio may be heterogeneous, and the variances may be infinite. For example, the result covers every sufficiently large portfolio of Pareto risks whose scale parameters lie in a compact subset of $\oointerval0{+\infty}$ and whose tail indices lie in a compact subset of $\oointerval1{+\infty}$. The portfolio size from which equality is proved depends only on the constants in these conditions. It is far larger than practical sizes, so the result is one of existence. The proof uses the joint mixability of bounded risks beyond a portfolio size proportional to the length of their support. This property is known (Shmalo, 2026; Kulhia, 2026), and we include a proof based on a theorem of Wang and Wang (2016).
\end{abstract}



\section{Introduction}\label{sec:intro}

In insurance and banking regulation, capital requirements are routinely computed for an aggregate loss $X_1+\dots+X_n$ whose marginal distributions $F_1,\dots,F_n$ can be calibrated from loss data or internal models, whereas the joint dependence structure remains poorly identified, especially in the extreme tail. Because Value-at-Risk ($\VaR$) is not subadditive, the worst-case $\VaR_\alpha(X_1+\dots+X_n)$ over all dependence structures compatible with $F_1,\dots,F_n$ has become a central benchmark for quantifying dependence model risk~\cite{EPR2013}.

Two risks with the uniform distribution on $[0,1]$ illustrate the problem at the level $\alpha=0.9$. The individual Values-at-Risk are $0.9$. If the two risks are equal, the Value-at-Risk of the sum is $1.8$. The worst dependence is different (Figure~\ref{fig:uniform}). On an event of probability $0.1$, both risks exceed $0.9$, and the excesses $Y_1$ and $Y_2$, which are uniform on $[0,0.1]$, satisfy $Y_2=0.1-Y_1$. The sum is then equal to $1.9$ on this event, and its Value-at-Risk is $1.9$. No dependence gives a larger value, since the sum of the two Expected Shortfalls is $2\times0.95=1.9$. The worst case thus makes the sum constant in the tail.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
\foreach \s in {0,7.2}{\begin{scope}[xshift=\s cm]
\draw[black!45] (0,0) rectangle (4,4);
\draw[black!30, dashed] (3.6,0)--(3.6,4) (0,3.6)--(4,3.6);
\node[below] at (0,0) {$0$}; \node[below] at (3.5,0) {$0.9$}; \node[below] at (4.05,0) {$1$};
\node[left] at (0,3.6) {$0.9$}; \node[left] at (0,4.05) {$1$};
\node[below] at (2,-.45) {first risk}; \node[rotate=90, above] at (-.6,2) {second risk};
\end{scope}}
\draw[black, line width=.9pt] (0,0)--(3.6,3.6);
\draw[seriestwo, line width=2.4pt] (3.6,3.6)--(4,4);
\node at (2,4.4) {equal risks: $\VaR_{0.9}=1.8$};
\begin{scope}[xshift=7.2cm]
\draw[black, line width=.9pt] (0,3.6)--(3.6,0);
\draw[seriestwo, line width=2.4pt] (3.6,4)--(4,3.6);
\node at (2,4.4) {worst dependence: $\VaR_{0.9}=1.9$};
\end{scope}
\end{tikzpicture}
\caption{Two dependence structures for two risks with the uniform distribution on $[0,1]$. The pair of risks is uniformly distributed on the segments. The thick segment carries the worst $10\,\%$ of the scenarios. On the right, the sum is equal to $1.9$ on the thick segment and to $0.9$ on the thin one.}\label{fig:uniform}
\end{figure}

Exact evaluation of this worst-case $\VaR_\alpha$ is closely linked to \emph{joint mixability}, the existence of a coupling whose sum is almost surely constant. This connection was established by Wang and Wang~\cite{WangWang2011} and Wang, Peng, and Yang~\cite{WPY2013}, who obtained an explicit formula for all portfolio sizes $n$ when the risks are identically distributed with a decreasing density beyond their individual $\VaR_\alpha$. More recently, Blanchet, Lam, Liu, and Wang~\cite{BLLW2025} established a general upper bound, the \emph{convolution bound}, for arbitrary marginal distributions, proved its sharpness under decreasing tail densities and in several structured settings, and highlighted its sharpness under general shape-free assumptions as an open challenge. Liu, Liu, and Teng~\cite{LiuLiuTeng2025} recently extended the convolution bounds and proved sharpness in further cases with monotone densities or with a condition on the total mass of the marginals, for a fixed number of risks. In practice, however, tail densities of realistic loss portfolios are seldom monotone: catastrophe exposures with characteristic event sizes, mixtures of attritional and large-claim regimes, or layered reinsurance structures naturally produce multiple modes, flat regions, and point masses above the individual $\VaR_\alpha$ thresholds.

When no monotonicity assumption is available, existing general results are largely asymptotic: for wide classes of marginal distributions, the ratio of the worst-case $\VaR_\alpha$ to the sum of the individual Expected Shortfalls ($\ES_\alpha$) converges to $1$ as $n\to+\infty$~\cite{PWW2013,PR2014,EWW2015}. Such asymptotic equivalence leaves open whether the sharper finite-$n$ convolution bound of~\cite{BLLW2025} is \emph{exactly attained} once $n$ is large. In the bounded setting, a parallel body of work on complete and joint mixability, which originates with Puccetti, Wang, and Wang~\cite{PWW2012} and an open question posed by Wang~\cite{Wang2015}, has recently shown that absolutely continuous distributions on bounded intervals become completely mixable for large $n$~\cite{Jayadevan2026,Shmalo2026}, with a heterogeneous extension by Kulhia~\cite[Theorem~138]{Kulhia2026}, formalized in Lean~\cite{MixesLean}. The last two authors give an explicit portfolio size that is linear in the length of the support. For large portfolios of bounded risks, the sum of the Expected Shortfalls is therefore attained exactly.

The main contribution of this paper is to bridge the gap between asymptotic equivalence and exact finite-$n$ attainment for \emph{unbounded} risks without any assumption on the shape of the tail densities. Under a local lower bound on the density immediately above each individual $\VaR_\alpha$ and mild tail regularity, Theorem~\ref{thm:main} proves that the convolution bound is exactly attained for all $n\ge N$, where $N$ depends only on the regularity constants of the class. The marginal distributions may all be different, and their variances may be infinite. The number $N$ given by the proof is far larger than practical portfolio sizes (Remark~\ref{rem:smalln}). The interest of the theorem is that a formula that can be computed is the exact worst case for large portfolios, and that the proof describes a dependence structure that attains it. For bounded risks, Theorem~\ref{thm:bounded} gives a threshold that is linear in the length of the support. Thresholds of this kind are known, with smaller constants~\cite{Shmalo2026,Kulhia2026}. We include a proof because the proof of Theorem~\ref{thm:main} depends on this linearity: there, the truncated support grows linearly with $n$. Table~\ref{tab:known} compares the results.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.4cm}>{\raggedright\arraybackslash}p{6.4cm}>{\raggedright\arraybackslash}p{3.7cm}@{}}
\toprule
Result & Condition on the distributions above the $\VaR_\alpha$ & Portfolio size\\
\midrule
Wang, Peng, and Yang~\cite{WPY2013} & identical, decreasing density & every $n$\\
Blanchet et al.~\cite{BLLW2025} & decreasing densities, increasing densities, and several structured cases & every $n$\\
& no condition & $n\le2$\\
Liu, Liu, and Teng~\cite{LiuLiuTeng2025} & monotone densities, or a condition on the total mass & fixed $n$\\
Shmalo~\cite{Shmalo2026} & identical, supported on $[0,R]$, density at least $q/H$ on an interval of length $H$ & $n\ge(12R/H+1)/q$\\
Kulhia~\cite[Corollary~136]{Kulhia2026} & the same as in~\cite{Shmalo2026} & $\lfloor qn\rfloor\ge\max(4,2R/H)$\\
Kulhia~\cite[Theorem~138]{Kulhia2026} & the same, but the distributions may be different & $n$ of order $12R/(Hq)$\\
Theorem~\ref{thm:bounded} & the same as in \cite[Theorem~138]{Kulhia2026} & $n$ of order $54R/(Hq)$, see~\eqref{eq:N}\\
Theorem~\ref{thm:main} & unbounded, density bounded below near the $\VaR_\alpha$, no condition on the shape & $n\ge N$, not optimized\\
\bottomrule
\end{tabular}
\caption{Conditions under which the convolution bound, or the sum of the Expected Shortfalls for bounded risks, is known to be attained.}\label{tab:known}
\end{table}

\subsection{Problem formulation and main results}

We begin by formalizing the risk measures, the tail excess distributions, and the convolution functional of~\cite{BLLW2025}.

\begin{definition}[Value-at-Risk, Expected Shortfall, and convolution functional]\label{def:setting}
Fix a confidence level $\alpha\in\oointerval01$. For a real-valued random variable $X$, its upper Value-at-Risk is
\[
\VaR_\alpha(X)\defeq\inf\{x\in\R:\PP(X\le x)>\alpha\},
\]
and, provided $\EE[\max(X,0)]<+\infty$, its Expected Shortfall is
\[
\ES_\alpha(X)\defeq\frac1{1-\alpha}\int_\alpha^1\VaR_u(X)\,du.
\]
Given marginal probability distributions $F_1,\dots,F_n$ on $\R$ with $X_i\sim F_i$, set $a_i\defeq\VaR_\alpha(X_i)$. The \emph{tail excess distribution} $G_i$ is the probability measure on $\cointerval0{+\infty}$ characterized by its survival function
\[
\overline G_i(x)\defeq G_i(\oointerval{x}{+\infty})\defeq\frac{\PP(X_i>a_i+x)}{1-\alpha},\qquad x\ge0,
\]
together with the point mass $G_i(\{0\})\defeq1-\overline G_i(0)\ge0$. Its left-continuous quantile function is $Q_i(v)\defeq\inf\{x\ge0:\overline G_i(x)\le1-v\}$ for $v\in\oointerval01$, with $Q_i(0)\defeq0$. On the set $\Delta_n^\circ\defeq\{\boldsymbol{\beta}=(\beta_1,\dots,\beta_n)\in[0,1]^n:\bar\beta<1\}$, where $\bar\beta\defeq\sum_{i=1}^n\beta_i$, the \emph{convolution functional} is defined by
\begin{equation}\label{eq:f}
f(\boldsymbol{\beta})\defeq\frac1{1-\bar\beta}\sum_{i=1}^n\int_{\bar\beta-\beta_i}^{1-\beta_i}Q_i(v)\,dv.
\end{equation}
\end{definition}

Right-continuity of the cumulative distribution function of $X_i$ yields $\PP(X_i\le a_i)\ge\alpha$, so $\overline G_i(0)\in[0,1]$ and $G_i$ is indeed a well-defined probability measure on $\cointerval0{+\infty}$. Moreover, $a_i+Q_i((u-\alpha)/(1-\alpha))$ agrees with $\VaR_u(X_i)$ for almost every $u\in\oointerval\alpha1$, so the mean of $G_i$ is $\int_0^1Q_i(v)\,dv=\ES_\alpha(X_i)-a_i$, and in particular $f(\mathbf{0})=\sum_{i=1}^n(\ES_\alpha(X_i)-a_i)$, where $\mathbf{0}\defeq(0,\dots,0)\in\Delta_n^\circ$. Using the upper quantile $\VaR_\alpha$ ensures that $\VaR_\alpha(S)\ge t$ if and only if $\PP(S\ge t)\ge1-\alpha$, so the supremum of $\VaR_\alpha(X_1+\dots+X_n)$ over all couplings is attained as a maximum. By the convolution bound~\cite{BLLW2025} (see Lemma~\ref{lem:upper}), every coupling with marginals $F_1,\dots,F_n$ satisfies
\[
\VaR_\alpha(X_1+\dots+X_n)\le\sum_{i=1}^na_i+\inf_{\boldsymbol{\beta}\in\Delta_n^\circ}f(\boldsymbol{\beta}).
\]

The functional $f$ has the following meaning. In the tail event, the $i$-th risk alone is extremely large with probability $\beta_i$, and another risk is extremely large with probability $\bar\beta-\beta_i$. The level $v$ of the $i$-th excess is then taken in the upper part $\oointerval{1-\beta_i}1$ of the unit interval in the first case and in the lower part $\oointerval0{\bar\beta-\beta_i}$ in the second case. The middle part remains for the event of probability $1-\bar\beta$ on which no risk is extremely large. The number $f(\boldsymbol\beta)$ is the expected sum of the excesses given this event.

\begin{example}[Three exponential risks]\label{ex:exp}
Consider three exponential risks with mean $1$. Their excesses above $\VaR_\alpha$ also have the exponential distribution with mean $1$. Their density is decreasing, and by symmetry the bound of~\cite{WPY2013} minimizes $f(b,b,b)$. The minimum is attained at $b\approx0.0945$ and is equal to $2.778$, while the sum of the three expected excesses is $f(0,0,0)=3$. In the worst case, with the conditional probability $3b\approx0.284$, one excess is larger than $2.36$ and the two others are smaller than $0.21$. With the remaining probability, the three excesses have the constant sum $2.778$. Figure~\ref{fig:slices} shows the three parts of the unit interval.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small, x=9.2cm, y=1cm]
\foreach \y/\n in {2/1,1/2,0/3}{
\draw[fill=black!10] (0,\y) rectangle (.189,\y+.55);
\draw[fill=white] (.189,\y) rectangle (.9055,\y+.55);
\draw[fill=seriestwo!75] (.9055,\y) rectangle (1,\y+.55);
\node[left] at (-.01,\y+.27) {excess \n};
\node at (.0945,\y+.27) {$<0.21$}; \node at (.547,\y+.27) {between $0.21$ and $2.36$};}
\node[below] at (0,0) {$0$}; \node[below] at (.189,0) {$\bar\beta-\beta_i$}; \node[below] at (.8955,0) {$1-\beta_i$}; \node[below] at (1.01,0) {$1$};
\node[above, align=center] at (.0945,2.6) {another excess\\ is extremely large};
\node[above, align=center] at (.547,2.6) {no excess is extremely large,\\ the sum is $2.778$};
\node[above right, align=left] at (.9,2.6) {this excess is\\ larger than $2.36$};
\end{tikzpicture}
\caption{Use of the levels $v\in\oointerval01$ of the three excesses of Example~\ref{ex:exp} in the worst dependence, with $\beta_1=\beta_2=\beta_3=0.0945$. The orange part of one row is coupled with the light gray parts of the two other rows. The white parts are coupled together.}\label{fig:slices}
\end{figure}

\begin{definition}[Joint and complete mixability]\label{def:mixability}
Probability distributions $P_1,\dots,P_n$ on $\R$ are \emph{jointly mixable} if there exist random variables $X_i\sim P_i$ ($i=1,\dots,n$) on a common probability space such that $X_1+\dots+X_n$ is almost surely constant. When $P_1=\dots=P_n=P$, the distribution $P$ is called \emph{$n$-completely mixable} (or simply \emph{completely mixable} when $n$ is clear from context).
\end{definition}

Joint mixability translates directly into worst-case $\VaR_\alpha$ by conditioning on a tail event of probability $1-\alpha$. Indeed, if the tail excess distributions $G_1,\dots,G_n$ are jointly mixable, a coupling $(Y_1,\dots,Y_n)$ with constant sum $\sum_{i=1}^n\EE[Y_i]=\sum_{i=1}^n(\ES_\alpha(X_i)-a_i)$ can be placed on an event $D$ of probability $1-\alpha$ by setting $X_i=a_i+Y_i$ on $D$ and completing the lower part of each $F_i$ on $D^c$ (Lemma~\ref{lem:upper}). On $D$ the aggregate loss equals $\sum_{i=1}^n\ES_\alpha(X_i)$, giving $\VaR_\alpha(X_1+\dots+X_n)\ge\sum_{i=1}^n\ES_\alpha(X_i)$, which matches the upper bound at $\boldsymbol{\beta}=\mathbf{0}$. For unbounded risks, $G_1,\dots,G_n$ need not be jointly mixable as a whole; to attain $\sum_{i=1}^na_i+f(\boldsymbol{\beta})$, it is then necessary that the middle parts of the excesses, whose levels lie in $\oointerval{\bar\beta-\beta_i}{1-\beta_i}$, have a constant sum.

\paragraph{Standing assumptions.}
Let $c,\eps,x_0>0$, and let $\omega\colon\cointerval0{+\infty}\to\cointerval0{+\infty}$ be a nonincreasing function satisfying $\lim_{x\to+\infty}\omega(x)=0$. We assume that for every $i\in\{1,\dots,n\}$:
\begin{enumerate}
\item[(A)] $G_i(\ocinterval{x}{x'})\ge c\,(x'-x)$ for all $0\le x<x'\le\eps$.
\item[(B)] $\int_{\oointerval{x}{+\infty}}w\,G_i(dw)\le\omega(x)$ for all $x\ge0$.
\item[(C)] There exists a nonincreasing function $\kappa_i\colon\cointerval{x_0}{+\infty}\to\cointerval0{+\infty}$ such that $G_i(\ocinterval{x}{x'})\le\kappa_i(x)\,(x'-x)$ and $x^2\kappa_i(x)\le\omega(x)$ for all $x_0\le x<x'$.
\end{enumerate}
Condition~(A) requires that each $G_i$ admits a Lebesgue density component bounded below by $c$ immediately above $\VaR_\alpha(X_i)$, while condition~(B) provides uniform tail integrability. When $G_i$ has a density $g_i$ on $\cointerval{x_0}{+\infty}$, condition~(C) holds with $\kappa_i(x)=\sup_{w\ge x}g_i(w)$ whenever $x^2g_i(x)\to0$ uniformly as $x\to+\infty$. This always holds if the densities $g_i$ are nonincreasing on $\cointerval{x_0}{+\infty}$, after an enlargement of $x_0$ and $\omega$, since~(B) gives $\frac38x^2g_i(x)\le\int_{x/2}^xw\,g_i(w)\,dw\le\omega(x/2)$ for $x\ge2x_0$. The distributions $G_1,\dots,G_n$ may all be different. No condition is imposed on $G_i$ on the intermediate interval $\oointerval{\eps}{x_0}$: the distributions may have arbitrarily many modes, gaps, or atoms there.

\begin{mainresult}
\begin{theorem}\label{thm:main}
Suppose that \textup{(A)}, \textup{(B)}, and \textup{(C)} hold. Then there exists an integer $N$, depending only on $c$, $\eps$, $x_0$, and $\omega$, such that for all $n\ge N$,
\begin{equation}\label{eq:main}
\max\,\VaR_\alpha(X_1+\dots+X_n)=\sum_{i=1}^na_i+\min_{\boldsymbol{\beta}\in\Delta_n^\circ}f(\boldsymbol{\beta}),
\end{equation}
where the maximum is taken over all joint distributions with marginal distributions $F_1,\dots,F_n$. If $G_1=\dots=G_n$, the minimum is attained at a symmetric vector with $\beta_1=\dots=\beta_n$.
\end{theorem}
\end{mainresult}

The quantity $\VaR_\alpha$ is the upper quantile here. The lower quantile is not larger, so the right-hand side of~\eqref{eq:main} is an upper bound for it as well.

When $G_1=\dots=G_n$ and $n\ge N$, writing $Q\defeq Q_i$, the right-hand side of~\eqref{eq:main} simplifies to
\[
n\,a_1+n\min_{0\le b<1/n}\frac1{1-nb}\int_{(n-1)b}^{1-b}Q(v)\,dv,
\]
recovering the exact formula proved by Wang, Peng, and Yang~\cite{WPY2013} for all $n$ under a decreasing tail density. When the tail excess distributions are uniformly bounded, the minimum in~\eqref{eq:main} is attained at $\boldsymbol{\beta}=\mathbf{0}$ for large $n$, the positivity requirement need not be placed at the left endpoint $0$, and the threshold portfolio size is completely explicit.

\begin{mainresult}
\begin{theorem}[Bounded risks]\label{thm:bounded}
Let $0<H\le R$ and $0<q\le1$. Suppose that every $G_i$ is supported on $[0,R]$ and that for each $i\in\{1,\dots,n\}$ there exists an interval $J_i\subset[0,R]$ of length $H$ such that $G_i\ge q\,U(J_i)$, where $U(J_i)$ denotes the uniform distribution on $J_i$ (that is, the absolutely continuous part of $G_i$ has density at least $q/H$ on $J_i$). Then for every
\begin{equation}\label{eq:N}
n\ge\Big(\frac{36R}H+2\Big)\Big(\frac3{2q}+1\Big),
\end{equation}
the worst-case $\VaR_\alpha(X_1+\dots+X_n)$ is equal to $\sum_{i=1}^n\ES_\alpha(X_i)$.
\end{theorem}
\end{mainresult}

Theorem~\ref{thm:bounded} is not new in substance. Jayadevan~\cite{Jayadevan2026} and Shmalo~\cite{Shmalo2026} answer the question of Wang~\cite{Wang2015} for identical distributions, and Kulhia~\cite[Theorem~138]{Kulhia2026} treats different distributions. The last two give smaller thresholds than~\eqref{eq:N}. For identical distributions with $R/H=2$ and $q=\frac12$, \cite[Corollary~136]{Kulhia2026} requires $n\ge8$, \cite{Shmalo2026} requires $n\ge50$, and~\eqref{eq:N} gives $296$. We derive Theorem~\ref{thm:bounded} from Lemma~\ref{lem:mix} in Section~\ref{sec:lemmas}.

\begin{remark}[Linear scaling in the length of the support]\label{rem:linear}
The threshold~\eqref{eq:N} is of order $R/(Hq)$. It is therefore linear in the ratio $R/H$. The proof of Theorem~\ref{thm:main} uses this property. There, the excesses above $\delta n$ are treated separately, for a small constant $\delta>0$. The remaining truncated distributions are supported on $[0,\delta n]$, with a uniform part of length $H=\eps/2$ and weight $q=c\eps/4$ that do not depend on $n$. Hence $R/H=2\delta n/\eps$, and the threshold is at most $n/2+O(1)$ if $\delta$ is small enough. With a threshold growing faster than linearly in $R/H$, this construction would fail.
\end{remark}

\begin{example}[Parametric families]\label{ex:parametric}
Consider a Pareto loss $X$ with survival function $\PP(X>t)=(t_0/t)^\gamma$ for $t\ge t_0>0$ and tail index $\gamma>1$. Then $a=\VaR_\alpha(X)=t_0(1-\alpha)^{-1/\gamma}$, and its tail excess distribution $G$ satisfies
\[
\overline G(x)=\Big(1+\frac xa\Big)^{-\gamma},\qquad g(x)=\frac\gamma a\Big(1+\frac xa\Big)^{-\gamma-1},\qquad x\ge0.
\]
Condition~(A) holds on $[0,a]$ since $g$ is continuous and positive at $0$, while~(B) holds because $\int_x^{+\infty} w\,g(w)\,dw=O(x^{1-\gamma})\to0$ as $x\to+\infty$. Since $g$ is nonincreasing, condition~(C) holds with $\kappa(x)=g(x)$, as $x^2g(x)=O(x^{1-\gamma})\to0$ for every $\gamma>1$.

Consider now a heterogeneous portfolio of Pareto losses with parameters $t_{0,i}\in[t_-,t_+]$ and $\gamma_i\in[\gamma_-,\gamma_+]$, where $0<t_-\le t_+<+\infty$ and $1<\gamma_-\le\gamma_+<+\infty$. All the estimates above are uniform, and conditions~(A)--(C) hold with a function $\omega(x)$ of order $x^{1-\gamma_-}$. Theorem~\ref{thm:main} therefore covers every such portfolio, including those that contain risks with infinite variance ($1<\gamma_i\le2$). The threshold $N$ depends on $\alpha$, $t_\pm$, and $\gamma_\pm$ only.

The same uniformity shows that every portfolio whose risks are drawn from a finite list of lognormal distributions, gamma distributions, Weibull distributions, and Pareto distributions with index $\gamma>1$ satisfies~\textup{(A)}--\textup{(C)}, because their densities are positive and continuous on the interior of the support, and $x^2g(x)\to0$ with $g$ nonincreasing for large $x$. Moreover, modifying these distributions arbitrarily on $\oointerval{\eps}{x_0}$, for example by mixing in multimodal components or atoms supported in $\oointerval{\eps}{x_0}$, preserves the conditions.
\end{example}

Condition~(A) cannot simply be dropped from Theorem~\ref{thm:main}, even for homogeneous smooth tails with an atom at $0$.

\begin{example}[A gap above the Value-at-Risk]\label{ex:gap}
Let $G_1=\dots=G_n=G$, where $G$ has an atom $p_0\defeq G(\{0\})\in\oointerval01$, assigns no mass to the gap $\oointerval01$, and admits a positive continuous density on $\cointerval1{+\infty}$ satisfying~\textup{(B)} and~\textup{(C)} with unbounded support. Let $m\defeq\int_0^1Q(v)\,dv\in\oointerval0{+\infty}$. For all sufficiently large $n$, the convolution bound is strictly larger than the worst-case $\VaR_\alpha$:
\[
\max\,\VaR_\alpha(X_1+\dots+X_n)<n\,a_1+\min_{\boldsymbol{\beta}\in\Delta_n^\circ}f(\boldsymbol{\beta}).
\]
The reason is the following. On the event where no excess is extremely large, the sum has to be equal to a constant $s$. If one excess lies slightly below $s$, the others must have a sum in $\oointerval01$, which is impossible because each of them is equal to $0$ or at least $1$. The proof is given in Section~\ref{sec:gap}. The example does not cover densities that are positive but tend to $0$ at the $\VaR_\alpha$.

\end{example}

\begin{remark}[Size of the threshold]\label{rem:smalln}
The threshold $N$ that results from the proof of Theorem~\ref{thm:main} is very large. For identical Pareto risks with $a_i=1$ and $\eps=1$, the strongest condition in the proof requires about $3\cdot10^{12}$ risks for the tail index $2$ and $4\cdot10^{21}$ risks for the tail index $\frac32$. This condition is that $3\,\omega(\delta n)/\delta^2$ is small compared with $c$ in~\eqref{eq:rest}. At these sizes, the convolution bound and the sum of the Expected Shortfalls are almost equal. Theorem~\ref{thm:main} is therefore a result of existence. In the numerical examples of Section~\ref{sec:numerics}, equality already holds for every $n$ that we tested, up to the discretization error.
\end{remark}

\subsection{Overview of the construction}

The proof builds a coupling of the tail excesses $Y_i\sim G_i$ whose sum is at least $f(\boldsymbol{\beta})$ almost surely, at a minimizer $\boldsymbol{\beta}$ of $f$. The coupling is explicit except for one step, which uses an existence theorem of Wang and Wang~\cite{WangWang2016}. First-order optimality conditions at $\boldsymbol{\beta}$ dictate a natural decomposition of the tail event. On an event of small probability $\bar\beta$, a single risk takes an extreme value above a threshold of order $n$ while the remaining risks sit close to their individual $\VaR_\alpha$ values, and the extra excess of the large risk compensates their combined shortfall. In a heterogeneous portfolio, the large risks have different sizes and different probabilities $\beta_k$. We therefore let the shortfall of the other risks depend on the excess of the large risk itself (Lemma~\ref{lem:sharing}). On the complementary event of probability $1-\bar\beta$, the shifted truncated excesses must sum to a constant $y$ of order $n$, even though individual terms can still be as large as $y$. We peel off single moderately large excesses exceeding $\delta n$ (for a small constant $\delta>0$) via an explicit conditional coupling, and apply our linear joint-mixability lemma (Lemma~\ref{lem:mix}) to the residual marginals supported on $[0,\delta n]$. Section~\ref{sec:lemmas} develops the coupling lemmas and proves Theorem~\ref{thm:bounded}; Section~\ref{sec:proof} carries out the proof of Theorem~\ref{thm:main}. Section~\ref{sec:gap} proves the statement in Example~\ref{ex:gap}, and Section~\ref{sec:numerics} contains the numerical examples. Figure~\ref{fig:scheme} summarizes the logical dependencies.

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\fontsize{8.3}{10.1}\selectfont,
  execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000\thinmuskip=3mu\medmuskip=4mu\thickmuskip=5mu},
  box/.style={draw=black!50, rounded corners=3pt, align=center, inner sep=3.5pt, minimum height=10mm, text width=40mm},
  analytic/.style={box, fill=green!12!white},
  certified/.style={box, draw=orange!70!black, fill=orange!13},
  literature/.style={box, fill=black!13},
  result/.style={box, draw=black, very thick, fill=green!7!white},
  open/.style={box, draw=red!55!black, dashed, fill=red!4},
  dependency/.style={-{Stealth[length=2mm]}, black!65, thick, rounded corners=3pt},
  heading/.style={font=\bfseries\fontsize{8.5}{10}\selectfont, text=black!65},
  panel/.style={draw=black!40, rounded corners=4pt, inner sep=6pt, fill=black!2}
]

\node[heading] at (0.0,1.00) {Literature};
\node[heading] at (4.8,1.00) {Lemmas (Sec.~\ref*{sec:lemmas})};
\node[heading] at (9.6,1.00) {Proof steps (Sec.~\ref*{sec:proof})};
\node[heading] at (14.4,1.00) {Results};
\node[literature] (litred) at (0.00,-1.55) {\textbf{Tail excesses}\\
  Bernard, Jiang, and Wang;\\ Blanchet, Lam, Liu,\\ and Wang};
\node[literature] (litmix) at (0.00,-4.65) {\textbf{Joint mixability}\\
  Wang and Wang};
\node[analytic] (share) at (4.80,0.00) {\textbf{Sharing the shortfall}\\
  Risks of different sizes\\
  Lemma~\ref*{lem:sharing}};
\node[analytic] (upper) at (4.80,-1.55) {\textbf{Reduction}\\
  $m(G_1,\dots,G_n)\le f(\boldsymbol\beta)$\\
  Lemma~\ref*{lem:upper}};
\node[analytic] (range) at (4.80,-3.10) {\textbf{Bounded-range sums}\\
  Sum within a length $R$\\
  Lemma~\ref*{lem:range}};
\node[analytic] (mix) at (4.80,-4.65) {\textbf{Linear joint mixability}\\
  $n$ of order $R/H$ suffices\\
  Lemma~\ref*{lem:mix}};
\node[analytic] (s3) at (9.60,0.00) {\textbf{One extremely large risk}\\
  It offsets the others\\
  Step 3};
\node[analytic] (s12) at (9.60,-1.55) {\textbf{Choice of $\boldsymbol\beta$}\\
  First-order conditions\\
  Steps 1 and 2};
\node[analytic] (s4) at (9.60,-4.65) {\textbf{Rest of the tail}\\
  Peeling, then mixing\\
  Step 4};
\node[result] (main) at (14.40,-1.55) {\textbf{Large portfolios}\\
  Worst VaR $=\sum_ia_i+\min f$\\
  Theorem~\ref*{thm:main}};
\node[result] (bounded) at (14.40,-6.40) {\textbf{Bounded risks}\\
  Worst VaR $=\sum_i\mathrm{ES}_\alpha(X_i)$\\
  Theorem~\ref*{thm:bounded}};
\begin{scope}[on background layer]
  \draw[dependency] (litred) -- (upper);
  \draw[dependency] (upper) -- (s12);
  \draw[dependency] (litmix) -- (mix);
  \draw[dependency] (range) -- (mix);
  \draw[dependency] (mix) -- (s4);
  \draw[dependency] (share) -- (s3);
  \draw[dependency] (s12) -- (s3);
  \draw[dependency] (s12) -- (s4);
  \draw[dependency] (s3.east) -- ++(0.35,0) |- ([yshift=2mm]main.west);
  \draw[dependency] (s4.east) -- ++(0.35,0) |- ([yshift=-2mm]main.west);
  \draw[dependency] (mix.south) |- (bounded.west);
  \draw[dependency] ([yshift=-2mm]upper.east) -- ++(0.28,0) |- ([yshift=2.5mm]bounded.west);
\end{scope}
\begin{scope}[shift={(-1.90,-7.90)}, every node/.style={font=\fontsize{8}{9.5}\selectfont, anchor=west}]
  \draw[draw=black, very thick, fill=green!7!white, rounded corners=1pt] (0,1.57) rectangle ++(0.28,0.24);
  \node at (0.4,1.69) {Result of the paper};
  \draw[draw=black!50, fill=green!12!white, rounded corners=1pt] (0,1.15) rectangle ++(0.28,0.24);
  \node at (0.4,1.27) {Analytical step};
  \draw[draw=black!50, fill=black!13, rounded corners=1pt] (0,0.73) rectangle ++(0.28,0.24);
  \node at (0.4,0.85) {Literature};
  \draw[dependency] (0,0.43) -- ++(0.56,0);
  \node at (0.65,0.43) {Used in the proof};
\end{scope}
\end{tikzpicture}
}
\caption{Structure of the proofs. Each arrow points from a statement to a step or a result whose proof uses it. Step~4 also uses the complete mixability of identical uniform distributions~\cite{RU2002}.}\label{fig:scheme}
\end{figure}

\section{Coupling lemmas and linear joint mixability}\label{sec:lemmas}

This section contains the four coupling lemmas used in the proofs. Lemma~\ref{lem:upper} reduces worst-case $\VaR_\alpha$ to maximizing the essential infimum of a coupled sum of tail excesses, proves the convolution upper bound, and characterizes equality. Lemma~\ref{lem:range} uses iterative countermonotonic coupling to keep the range of a sum of arbitrarily many bounded random variables within the length $R$ of a single marginal support. Lemma~\ref{lem:mix} replaces a sum within a length $R$ by a constant sum if each marginal distribution contains a uniform part of length $H$ and mass $q$. It gives the linear threshold~\eqref{eq:N} and proves Theorem~\ref{thm:bounded}. Its method, a random selection of one index per block and random tilts with mean zero, is also that of~\cite{MixesLean}. Lemma~\ref{lem:sharing} is an elementary statement on uniform distributions, which handles heterogeneous portfolios.

\begin{lemma}\label{lem:upper}
Let $m(G_1,\dots,G_n)$ denote the largest $s\ge0$ for which there exist $Y_i\sim G_i$ ($i=1,\dots,n$) with $Y_1+\dots+Y_n\ge s$ almost surely. Then
\[
\max\,\VaR_\alpha(X_1+\dots+X_n)=\sum_{i=1}^na_i+m(G_1,\dots,G_n),
\]
and $m(G_1,\dots,G_n)\le f(\boldsymbol{\beta})$ for every $\boldsymbol{\beta}\in\Delta_n^\circ$. Moreover, if $Y_i\sim G_i$ satisfy $\sum_{i=1}^nY_i\ge f(\boldsymbol{\beta})$ almost surely for some $\boldsymbol{\beta}\in\Delta_n^\circ$, then (possibly on an enlarged probability space) there exists an event $D$ of probability $\bar\beta$ such that on $D^c$, $\sum_{i=1}^nY_i=f(\boldsymbol{\beta})$ almost surely and the conditional distribution of each $Y_i$ given $D^c$ coincides with the distribution of $Q_i(U_i)$ for $U_i\sim U(\oointerval{\bar\beta-\beta_i}{1-\beta_i})$.
\end{lemma}

\begin{proof}
The first two assertions are due to~\cite{BJW2014,BLLW2025}; we include the short proof together with the equality characterization. The set of couplings with fixed marginals $G_1,\dots,G_n$ is tight, hence weakly compact. Since $\{\sum_{i=1}^ny_i\ge s-\gamma\}$ is closed for every $\gamma>0$, the Portmanteau theorem shows that the supremum $m(G_1,\dots,G_n)$ is attained.

Given $Y_i\sim G_i$ with $\sum_{i=1}^nY_i\ge s$ almost surely, let $D_0$ be an independent event of probability $1-\alpha$. Set $X_i\defeq a_i+Y_i$ on $D_0$, and on $D_0^c$ draw $X_i$ from the lower truncated distribution $F_i^-(B)\defeq\alpha^{-1}\big(F_i(B\cap\ocinterval{-\infty}{a_i})-(1-\alpha)G_i(\{0\})\ind{a_i\in B}\big)$, which is a valid probability measure since $F_i(\{a_i\})-(1-\alpha)G_i(\{0\})=\alpha-\PP(X_i<a_i)\ge0$. Then $X_i\sim F_i$ and $\PP(\sum_{i=1}^nX_i<\sum_{i=1}^na_i+s)\le\PP(D_0^c)=\alpha$, whence $\VaR_\alpha(\sum_{i=1}^nX_i)\ge\sum_{i=1}^na_i+s$. Conversely, for any coupling $(X_1,\dots,X_n)$ of $F_1,\dots,F_n$, let $t\defeq\VaR_\alpha(\sum_{i=1}^nX_i)$. Then $\PP(\sum_{i=1}^nX_i<t)\le\alpha$, so (enlarging the probability space if necessary) we may choose an event $D\subset\{\sum_{i=1}^nX_i\ge t\}$ with $\PP(D)=1-\alpha$. For every $x\ge0$,
\[
\PP(X_i>a_i+x\mid D)\le\frac{\PP(X_i>a_i+x)}{1-\alpha}=\overline G_i(x),
\]
so the conditional distribution of $X_i$ given $D$ is stochastically dominated by the distribution of $a_i+Y_i$ with $Y_i\sim G_i$. Applying a coordinatewise monotone coupling via Markov kernels conditionally on $(X_1,\dots,X_n)$ yields $Y_i\sim G_i$ with $a_i+Y_i\ge X_i$ almost surely for all $i$, hence $\sum_{i=1}^n(a_i+Y_i)\ge t$ almost surely.

For the upper bound, let $Y_i\sim G_i$ satisfy $\sum_{i=1}^nY_i\ge s$ almost surely. By the distributional transform (enlarging the space if needed), write $Y_i=Q_i(V_i)$ with $V_i\sim U(\oointerval01)$. The event $\bigcup_{i=1}^n\{V_i>1-\beta_i\}$ has probability at most $\bar\beta<1$, so it is contained in some event $D$ of probability $\bar\beta$. Outside $D$, we have $V_i\le1-\beta_i$ almost surely; hence the sub-probability measure $\mu_i(B)\defeq\PP(V_i\in B,\,D^c)$ is supported on $\oointerval0{1-\beta_i}$, has total mass $1-\bar\beta$, and admits a Lebesgue density $\rho_i\defeq d\mu_i/dv\in[0,1]$. Setting $q_i\defeq Q_i(\bar\beta-\beta_i)$ and using $\int_0^{1-\beta_i}\rho_i(v)\,dv=1-\bar\beta$, we obtain the identity
\[
\int_{\bar\beta-\beta_i}^{1-\beta_i}Q_i(v)\,dv-\EE[Y_i\ind{D^c}]
=\int_{\bar\beta-\beta_i}^{1-\beta_i}\big(Q_i(v)-q_i\big)\big(1-\rho_i(v)\big)\,dv
+\int_0^{\bar\beta-\beta_i}\big(q_i-Q_i(v)\big)\rho_i(v)\,dv\ge0,
\]
since $Q_i$ is nondecreasing. Summing over $i$ gives
\[
(1-\bar\beta)\,s\le\sum_{i=1}^n\EE[Y_i\ind{D^c}]\le\sum_{i=1}^n\int_{\bar\beta-\beta_i}^{1-\beta_i}Q_i(v)\,dv=(1-\bar\beta)\,f(\boldsymbol{\beta}),
\]
proving $s\le f(\boldsymbol{\beta})$. Equality $s=f(\boldsymbol{\beta})$ forces $\sum_{i=1}^nY_i=f(\boldsymbol{\beta})$ almost surely on $D^c$ and both nonnegative integrals above to vanish for every $i$: thus $\rho_i=1$ almost everywhere where $Q_i>q_i$ on $\oointerval0{1-\beta_i}$, $\rho_i=0$ almost everywhere where $Q_i<q_i$, and the remaining mass lies on $\{Q_i=q_i\}$. Pushing $\mu_i/(1-\bar\beta)$ forward by $Q_i$ therefore reproduces the distribution of $Q_i(U_i)$ with $U_i\sim U(\oointerval{\bar\beta-\beta_i}{1-\beta_i})$.
\end{proof}

\begin{lemma}\label{lem:range}
Let $P_1,\dots,P_k$ be probability distributions, each supported on an interval of length $R$. Then there exist random variables $X_i\sim P_i$ ($i=1,\dots,k$) such that the range of $X_1+\dots+X_k$ is contained in an interval of length $R$. In particular, $\big|\sum_{i=1}^kX_i-\EE[\sum_{i=1}^kX_i]\big|\le R$ almost surely.
\end{lemma}

\begin{proof}
We proceed by induction on $k$, the case $k=1$ being immediate. For $k\ge2$, assume that $X_1,\dots,X_{k-1}$ are coupled so that their sum $S\defeq X_1+\dots+X_{k-1}$ takes values in an interval of length $R$. Represent $S$ and $X_k$ countermonotonically via the same $V\sim U(\oointerval01)$: let $\varphi$ be a nonincreasing function on $\oointerval01$ with $\varphi(V)\sim S$ and range in an interval of length $R$, let $\psi$ be a nondecreasing function on $\oointerval01$ with $\psi(V)\sim P_k$ and range in an interval of length $R$, and lift $(X_1,\dots,X_{k-1})$ conditionally given $S=\varphi(V)$. For any $0<v<v'<1$,
\[
(\varphi+\psi)(v')-(\varphi+\psi)(v)=\big(\psi(v')-\psi(v)\big)-\big(\varphi(v)-\varphi(v')\big)
\]
is the difference of two numbers in $[0,R]$, so $|(\varphi+\psi)(v')-(\varphi+\psi)(v)|\le R$. Hence $S+X_k=(\varphi+\psi)(V)$ lies almost surely in a closed interval of length $R$, and therefore differs from its mean by at most $R$ almost surely.
\end{proof}

\begin{lemma}\label{lem:mix}
Let $0<H\le R$ and $0<q\le1$. Let $P_1,\dots,P_n$ be probability distributions supported on $[0,R]$ such that $P_i\ge q\,U(J_i)$ for an interval $J_i\subset[0,R]$ of length $H$ for every $i=1,\dots,n$. If $n$ satisfies~\eqref{eq:N}, then $P_1,\dots,P_n$ are jointly mixable.
\end{lemma}

The idea of the proof is the following. We set a small part of the uniform mass of each marginal distribution aside. Lemma~\ref{lem:range} couples the remaining parts so that their sum deviates from its mean by at most $R$. About $36R/H$ of the risks, selected at random, then take their value in the uniform part. We tilt the densities of these values so that their sum cancels the deviation. Each tilt is random and has mean zero, so it does not change the marginal distributions. The number of selected risks is of order $R/H$ because each tilt changes a mean by at most $H/12$.

\begin{proof}
For $|t|\le H/12$, let $D_t$ be the probability distribution on $[0,H]$ with density
\[
d_t(x)\defeq\frac1H\Big(\frac32-\frac xH\Big)+\frac{12\,t}{H^3}\Big(x-\frac H2\Big),\qquad x\in[0,H].
\]
This density is affine in $x$, integrates to $1$, is nonincreasing since its slope is $-\frac1{H^2}+\frac{12t}{H^3}\le0$, and is nonnegative since $d_t(H)=\frac1{2H}+\frac{6t}{H^2}\ge0$. Its mean is $\frac{5H}{12}+t\in[\frac H3,\frac H2]$. By the theorem of Wang and Wang~\cite{WangWang2016}, distributions with nonincreasing densities on $[0,H]$ and means $\mu_1,\dots,\mu_\ell$ are jointly mixable whenever $H\le\sum_{r=1}^\ell\mu_r\le(\ell-1)H$. Consequently, $D_{t_1},\dots,D_{t_\ell}$ are jointly mixable for every $\ell\ge3$ and every choice of $t_1,\dots,t_\ell\in[-H/12,H/12]$. The set of these couplings with constant sum is compact and depends on $(t_1,\dots,t_\ell)$ through a closed graph, so the coupling can be chosen as a measurable function of $(t_1,\dots,t_\ell)$. Furthermore, because $d_t(x)$ is affine in $t$, if $T$ is a random variable taking values in $[-H/12,H/12]$ with $\EE[T]=0$, then $\EE[d_T(x)]=d_0(x)$, so the mixture of $D_T$ is $D_0$. Finally, $d_0(x)\le d_0(0)=\frac3{2H}$ implies $U([0,H])\ge\frac23D_0$.

Set $\ell\defeq\lceil36R/H\rceil+1\ge37$ and $b\defeq\lfloor n/\ell\rfloor$. Since $\ell\le\frac{36R}H+2$, condition~\eqref{eq:N} yields $n/\ell\ge\frac3{2q}+1$, hence $b\ge\frac3{2q}$ and in particular $b\ge2$. Define $\pi\defeq1/b\le\frac23q$, and let $D_t^{(i)}$ be the translate of $D_t$ onto $J_i=[u_i,u_i+H]$. Then $P_i\ge q\,U(J_i)\ge\frac23q\,D_0^{(i)}\ge\pi D_0^{(i)}$, so
\[
P_i^\circ\defeq\frac{P_i-\pi D_0^{(i)}}{1-\pi}
\]
is a probability measure on $[0,R]$ for every $i\le\ell b$. Let $\varphi_i\defeq\int x\,P_i^\circ(dx)-u_i$; since both the mean of $P_i^\circ$ and $u_i$ lie in $[0,R]$, we have $\varphi_i\in[-R,R]$.

Partition $\{1,\dots,\ell b\}$ into $\ell$ blocks $B_1,\dots,B_\ell$ of size $b$ sorted in nondecreasing order of $\varphi_i$, so that $\max_{i\in B_r}\varphi_i\le\min_{i\in B_{r+1}}\varphi_i$ for $1\le r<\ell$. Independently across blocks, choose one index $j_r\in B_r$ uniformly at random. Let $\bar\varphi_r\defeq b^{-1}\sum_{i\in B_r}\varphi_i$ and $z_r\defeq\varphi_{j_r}-\bar\varphi_r$. Then $\EE[z_r]=0$, and because $|z_r|\le\max_{i\in B_r}\varphi_i-\min_{i\in B_r}\varphi_i$, the block ranges telescope to
\[
\sum_{r=1}^\ell|z_r|\le\max_{i\le\ell b}\varphi_i-\min_{i\le\ell b}\varphi_i\le2R.
\]

Conditioned on $(j_1,\dots,j_\ell)$, apply Lemma~\ref{lem:range} to generate $X_i\sim P_i^\circ$ for $i\in\{1,\dots,\ell b\}\setminus\{j_1,\dots,j_\ell\}$ and $X_i\sim P_i$ for $i>\ell b$. Letting $D'$ denote the deviation of their sum from its conditional mean, we have $\EE[D'\mid j_1,\dots,j_\ell]=0$ and $|D'|\le R$ almost surely. Define
\[
t_r\defeq\frac1{\ell-1}\sum_{r'\ne r}z_{r'}-\frac{D'}\ell,\qquad r=1,\dots,\ell.
\]
Then $|t_r|\le\frac{2R}{\ell-1}+\frac R\ell\le\frac{3R}{\ell-1}\le\frac H{12}$ and $\sum_{r=1}^\ell t_r=\sum_{r=1}^\ell z_r-D'$. Conditioned on $(j_1,\dots,j_\ell)$ and the variables already constructed, we use the joint mixability of $D_{t_1},\dots,D_{t_\ell}$ (translated to $J_{j_1},\dots,J_{j_\ell}$) to draw $X_{j_r}\sim D_{t_r}^{(j_r)}$ ($r=1,\dots,\ell$) with the deterministic conditional sum $\sum_{r=1}^\ell(u_{j_r}+\frac{5H}{12}+t_r)$. The total sum is then
\begin{align*}
\sum_{i=1}^nX_i
&=\sum_{i\le\ell b}(\varphi_i+u_i)-\sum_{r=1}^\ell(\varphi_{j_r}+u_{j_r})+\sum_{i>\ell b}\int x\,P_i(dx)+D'+\sum_{r=1}^\ell\Big(u_{j_r}+\frac{5H}{12}+t_r\Big)\\
&=\sum_{i\le\ell b}(\varphi_i+u_i)-\sum_{r=1}^\ell\bar\varphi_r+\sum_{i>\ell b}\int x\,P_i(dx)+\frac{5\ell H}{12},
\end{align*}
since $\varphi_{j_r}-z_r=\bar\varphi_r$; thus $\sum_{i=1}^nX_i$ is almost surely constant.

It remains to verify the marginals. For $i>\ell b$, $X_i\sim P_i$ by construction. For $i\in B_r$, we have $X_i\sim P_i^\circ$ conditionally on $\{j_r\ne i\}$ (which has probability $1-\pi$). Conditionally on $\{j_r=i\}$ (which has probability $\pi$), each $z_{r'}$ with $r'\ne r$ is independent of $j_r$ and therefore has zero conditional mean, and $\EE[D'\mid j_r=i]=0$ by the tower property. Hence $\EE[t_r\mid j_r=i]=0$, so the conditional distribution of $X_i$ given $\{j_r=i\}$ is the mixture $D_0^{(i)}$. Combining both events yields $\mathcal L(X_i)=\pi D_0^{(i)}+(1-\pi)P_i^\circ=P_i$.
\end{proof}

The last lemma distributes the shortfall of the small risks. It is used when one risk is extremely large. In Step~3 below, $r_k$ is an upper bound for the density of the $k$-th excess beyond its cutoff.

\begin{lemma}\label{lem:sharing}
Let $A_1,\dots,A_n$ be disjoint events with probabilities $\beta_1,\dots,\beta_n$, let $\bar\beta\defeq\sum_{k=1}^n\beta_k$, and let $r_k>0$ for every $k$ with $\beta_k>0$. Let $T\sim U(\oointerval01)$ be independent of these events, and set $\Sigma\defeq\beta_kT/r_k$ on $A_k$. For $j\in\{1,\dots,n\}$ and $s\ge0$, let
\[
h_j(s)\defeq\sum_{\substack{k\ne j\\\beta_k>0}}\min(r_k\,s,\beta_k).
\]
Then $r_j\Sigma$ is uniform on $\oointerval0{\beta_j}$ conditionally on $A_j$, and $h_j(\Sigma)$ is uniform on $\oointerval0{\bar\beta-\beta_j}$ conditionally on $\bigcup_{k\ne j}A_k$, whenever these events have positive probability. Moreover, $h_j(s)\le s\sum_{k:\,\beta_k>0}r_k$.
\end{lemma}

\begin{proof}
The first and the last assertions are immediate. For the second one, let $s_j\defeq\max\{\beta_k/r_k:k\ne j,\ \beta_k>0\}$. On $[0,s_j]$, the function $h_j$ is continuous and strictly increasing from $0$ to $\bar\beta-\beta_j$, and $0<\Sigma<s_j$ almost surely on $\bigcup_{k\ne j}A_k$. For $s\in[0,s_j]$,
\[
\PP\Big(\bigcup_{k\ne j}A_k\cap\{h_j(\Sigma)\le h_j(s)\}\Big)=\sum_{\substack{k\ne j\\\beta_k>0}}\beta_k\,\PP\Big(T\le\frac{r_ks}{\beta_k}\Big)=\sum_{\substack{k\ne j\\\beta_k>0}}\min(r_ks,\beta_k)=h_j(s).
\]
Since $h_j(s)$ takes every value in $[0,\bar\beta-\beta_j]$, this proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bounded}]
By Lemma~\ref{lem:mix}, the tail excess distributions $G_1,\dots,G_n$ are jointly mixable, so there exist $Y_i\sim G_i$ whose sum is almost surely constant and equal to $\sum_{i=1}^n\EE[Y_i]=f(\mathbf{0})$. By Lemma~\ref{lem:upper}, $m(G_1,\dots,G_n)=f(\mathbf{0})=\sum_{i=1}^n(\ES_\alpha(X_i)-a_i)$, and therefore $\max\,\VaR_\alpha(X_1+\dots+X_n)=\sum_{i=1}^n\ES_\alpha(X_i)$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

By Lemma~\ref{lem:upper}, to establish Theorem~\ref{thm:main} it suffices to construct, for all $n\ge N$, a vector $\boldsymbol{\beta}\in\Delta_n^\circ$ (symmetric when $G_1=\dots=G_n$) and a coupling $Y_i\sim G_i$ satisfying $\sum_{i=1}^nY_i\ge f(\boldsymbol{\beta})$ almost surely: Lemma~\ref{lem:upper} then gives $f(\boldsymbol{\beta})\le m(G_1,\dots,G_n)\le f(\tilde{\boldsymbol{\beta}})$ for every $\tilde{\boldsymbol{\beta}}\in\Delta_n^\circ$, showing simultaneously that $\boldsymbol{\beta}$ minimizes $f$ globally and that~\eqref{eq:main} holds.

The proof unfolds in four steps:
\begin{enumerate}
\item \emph{Choice of $\boldsymbol{\beta}$.} Minimize $f$ on the compact set $\{\bar\beta\le\tau\}$ and show that the minimizer lies strictly in the interior ($\bar\beta<\tau$) for large $n$, with target core sum $y\defeq f(\boldsymbol{\beta})-\sum_{i=1}^na_i'\ge\eta n$.
\item \emph{First-order optimality.} Differentiate $f$ at $\boldsymbol{\beta}$ to locate the upper cutoffs $x_k\ge y+a_k'$, deduce $\bar\beta=O(\omega(\eta n))$, and derive the bound~\eqref{eq:star} on the densities at these cutoffs.
\item \emph{One extremely large excess.} On disjoint events $A_k$ of probability $\beta_k$, couple the upper tail of $Y_k$ against the lower quantile slices of $Y_j$ ($j\ne k$) with Lemma~\ref{lem:sharing}, so that $Y_k-x_k$ compensates their total shortfall, ensuring $\sum_{i=1}^nY_i\ge f(\boldsymbol{\beta})$.
\item \emph{Joint mixability of the remaining core.} On $(\bigcup_kA_k)^c$, reduce the problem to finding a constant-sum coupling of the shifted quantile-truncated distributions $K_i$ on $[0,y]$; isolate single excesses in $\ocinterval{\delta n}{y}$ via an explicit conditional coupling, and apply Lemma~\ref{lem:mix} to the residual distributions supported on $[0,\delta n]$.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Throughout the proof, \emph{for large $n$} means for all $n\ge N$, where $N$ depends only on $c$, $\eps$, $x_0$, and $\omega$. Condition~(A) implies $c\eps\le G_i(\ocinterval0\eps)\le1$. We use three constants. The number $\tau$ is an upper bound for $\bar\beta$, the constant sum of Step~4 is at least $\eta n$, and $\delta n$ is the level above which an excess is treated separately. The value of $\delta$ makes the threshold of Lemma~\ref{lem:mix} at most $n/2+O(1)$. Define
\[
\eta\defeq\frac{c\eps^2}4,\qquad\tau\defeq\frac{c^2\eps^2}8\le\frac18,\qquad\delta\defeq\frac{c\eps^2}{1008}.
\]
For $0<v<v'<c\eps$, putting $x\defeq Q_i(v)<\eps$ and $x'\defeq Q_i(v')<\eps$, right-continuity of $G_i([0,\cdot])$ gives $G_i([0,x])\ge v$ while $G_i([0,x'-\gamma])<v'$ for all $\gamma\in\oointerval0{x'-x}$; applying~(A) and letting $\gamma\downarrow0$ yields the Lipschitz bound
\[
Q_i(v')-Q_i(v)\le\frac{v'-v}c\quad\text{and}\quad Q_i(v)\le\frac vc\qquad(0<v<v'<c\eps).
\]
In particular, $Q_i$ is continuous on $\cointerval0{c\eps}$ with $Q_i(0^+)=0$. By~(A) and~(B), the mean $m_i\defeq\int_0^1Q_i(v)\,dv$ of $G_i$ satisfies
\[
2\eta=\frac{c\eps^2}2=c\int_0^\eps w\,dw\le m_i\le\omega(0).
\]
By~(C), $G_i$ has no atoms on $\oointerval{x_0}{+\infty}$, and a dyadic decomposition over $\ocinterval{2^jx}{2^{j+1}x}$ together with the monotonicity of $\omega$ gives, for every $x\ge x_0$,
\begin{equation}\label{eq:tail}
\overline G_i(x)\le\sum_{j=0}^{+\infty}\kappa_i(2^jx)\,2^jx\le\sum_{j=0}^{+\infty}\frac{\omega(x)}{2^jx}=\frac{2\,\omega(x)}x.
\end{equation}

\paragraph{Step 1: choice of $\boldsymbol{\beta}$.}
Since $\tau\le\frac18<1$, the function $f$ is continuous on the compact set $\{\boldsymbol{\beta}\in[0,1]^n:\bar\beta\le\tau\}$. Let $\boldsymbol{\beta}$ minimize $f$ over this set; if $G_1=\dots=G_n$, we minimize only over the symmetric subset $\{\beta_1=\dots=\beta_n\}$, and every argument below applies verbatim. We first show that $\bar\beta<\tau$ for large $n$. For any $\boldsymbol{\beta}$ with $\bar\beta\le\tau$ and any $A>0$, we have $\bar\beta-\beta_i\le\tau\le c\eps/8<c\eps$, so $Q_i(v)\le v/c$ on $\oointerval0{\bar\beta-\beta_i}$, and $Q_i\le A+Q_i\ind{\{Q_i>A\}}$ yields
\begin{equation}\label{eq:parts}
\int_0^{\bar\beta-\beta_i}Q_i(v)\,dv\le\frac{\tau^2}{2c}=\frac{\tau c\eps^2}{16},\qquad
\sum_{i=1}^n\int_{1-\beta_i}^1Q_i(v)\,dv\le\tau A+n\,\omega(A).
\end{equation}
Fix $A>0$ (depending only on $c$, $\eps$, and $\omega$) such that $\omega(A)\le\tau c\eps^2/8$. Whenever $\bar\beta=\tau$, using $m_i\ge c\eps^2/2$ and~\eqref{eq:parts},
\[
(1-\tau)\Big(f(\boldsymbol{\beta})-\sum_{i=1}^nm_i\Big)\ge\tau\sum_{i=1}^nm_i-\frac{n\tau c\eps^2}{16}-\tau A-\frac{n\tau c\eps^2}8\ge\tau\Big(\frac5{16}\,n\,c\eps^2-A\Big),
\]
which is strictly positive for large $n$. Because $f(\mathbf{0})=\sum_{i=1}^nm_i$, the minimizer $\boldsymbol{\beta}$ must satisfy $\bar\beta<\tau$.

Set $f^*\defeq f(\boldsymbol{\beta})$ and
\[
a_i'\defeq Q_i(\bar\beta-\beta_i)\le\frac{\bar\beta}c\le\frac\tau c=\frac{c\eps^2}8\le\frac\eps8,\qquad y\defeq f^*-\sum_{i=1}^na_i'.
\]
Since $1-\bar\beta\le1$, $f^*$ is bounded below by the numerator of~\eqref{eq:f}. Combining $m_i\ge c\eps^2/2$ with~\eqref{eq:parts} gives $f^*\ge n\,c\eps^2(\frac12-\frac1{128}-\frac1{64})-\tau A\ge\frac7{16}\,n\,c\eps^2$ for large $n$. Subtracting $\sum_{i=1}^na_i'\le\frac18n\,c\eps^2$ yields
\begin{equation}\label{eq:y}
y\ge\eta\,n.
\end{equation}

\paragraph{Step 2: first-order conditions.}
Because $\bar\beta<\tau$, increasing $\beta_k$ slightly keeps the vector inside $\{\bar\beta\le\tau\}$, and if $\beta_k>0$ decreasing $\beta_k$ slightly does so as well. Since $Q_i$ is continuous at $\bar\beta-\beta_i<c\eps$, the one-sided partial derivatives of the numerator of~\eqref{eq:f} with respect to $\beta_k$ are $-Q_k((1-\beta_k)^-)-\sum_{i\ne k}a_i'$ on the right and $-Q_k((1-\beta_k)^+)-\sum_{i\ne k}a_i'$ on the left. By the quotient rule, the right-hand partial derivative of $f$ at $\boldsymbol{\beta}$ is $(f^*-Q_k((1-\beta_k)^-)-\sum_{i\ne k}a_i')/(1-\bar\beta)\ge0$, while for $\beta_k>0$ the left-hand partial derivative $(f^*-Q_k((1-\beta_k)^+)-\sum_{i\ne k}a_i')/(1-\bar\beta)$ is at most $0$. Hence
\begin{equation}\label{eq:first}
Q_k(v)\le y+a_k'\ \text{ for all }v<1-\beta_k,\qquad x_k\defeq Q_k((1-\beta_k)^+)\ge y+a_k'\ \text{ if }\beta_k>0.
\end{equation}
If $G_1=\dots=G_n$ and $\boldsymbol\beta$ is the symmetric minimizer, differentiating $b\mapsto\frac{n}{1-nb}\int_{(n-1)b}^{1-b}Q(v)\,dv$ yields the exact same inequalities~\eqref{eq:first}.

Now let $n$ be large enough that $\eta n>x_0$. For any $k$ with $\beta_k>0$, we have $x_k\ge y\ge\eta n>x_0$; since $G_k$ has no atoms above $x_0$, $\overline G_k$ is continuous at $x_k$ and thus $\beta_k=\overline G_k(x_k)$. Summing over $k$ via~\eqref{eq:tail} and~\eqref{eq:y} gives
\begin{equation}\label{eq:betabar}
\bar\beta\le\frac{2n\,\omega(\eta n)}{\eta n}=\frac{2\,\omega(\eta n)}\eta.
\end{equation}
Notice also that $\kappa_k(x_k)>0$ whenever $\beta_k>0$ (otherwise monotonicity of $\kappa_k$ and~\eqref{eq:tail} would force $\overline G_k(x_k)=0$). By~(C), $\kappa_k(x_k)\le\omega(x_k)/x_k^2\le\omega(\eta n)/(\eta n)^2$. Summing over $k$, we obtain for large $n$
\begin{equation}\label{eq:star}
n\sum_{k:\,\beta_k>0}\kappa_k(x_k)\le\frac{\omega(\eta n)}{\eta^2}\le c .
\end{equation}

\paragraph{Step 3: one extremely large risk.}
Let $A_1,\dots,A_n$ be disjoint events with $\PP(A_k)=\beta_k$ (total probability $\bar\beta<1$). On $A_k$, the $k$-th excess is larger than its cutoff $x_k$ and the others are smaller than $a_j'$. We choose a random variable $\Sigma$ such that $Y_k$ exceeds $x_k$ by at least $\Sigma$, while the others lose at most $\Sigma$ in total. We apply Lemma~\ref{lem:sharing} with $r_k\defeq\kappa_k(x_k)$ for $\beta_k>0$. Let $\Sigma$ and $h_j$ be the random variable and the functions defined there. On $A_k$ (for $\beta_k>0$), set
\[
Y_k\defeq Q_k\big(1-\beta_k+r_k\Sigma\big),\qquad Y_j\defeq Q_j\big(\bar\beta-\beta_j-h_j(\Sigma)\big)\quad(j\ne k).
\]
For each fixed $j$, on $A_j$ the argument $1-\beta_j+r_j\Sigma$ is uniform on $\oointerval{1-\beta_j}1$, while on $\bigcup_{k\ne j}A_k$ (probability $\bar\beta-\beta_j$) the argument $\bar\beta-\beta_j-h_j(\Sigma)$ is uniform on $\oointerval0{\bar\beta-\beta_j}$ by Lemma~\ref{lem:sharing}. Thus $Y_j$ realizes precisely the outer quantile slices $\oointerval0{\bar\beta-\beta_j}\cup\oointerval{1-\beta_j}1$ on $\bigcup_{k=1}^nA_k$.

To check that $\sum_{i=1}^nY_i\ge f^*$ on $A_k$, note that $Y_k\ge x_k>x_0$ and $\overline G_k(Y_k)\le\beta_k-r_k\Sigma$ by definition of $Q_k$. Hence $r_k\Sigma\le\overline G_k(x_k)-\overline G_k(Y_k)=G_k(\ocinterval{x_k}{Y_k})\le\kappa_k(x_k)(Y_k-x_k)$ by~(C), that is, $Y_k-x_k\ge\Sigma$. On the other hand, the Lipschitz bound for $Q_j$ on $\cointerval0{c\eps}$, the inequality $h_j(\Sigma)\le\Sigma\sum_lr_l$ and~\eqref{eq:star} give
\[
\sum_{j\ne k}(a_j'-Y_j)\le\sum_{j\ne k}\frac{h_j(\Sigma)}c\le\frac{n\,\Sigma}c\sum_{l:\,\beta_l>0}\kappa_l(x_l)\le\Sigma\le Y_k-x_k .
\]
Consequently, $\sum_{i=1}^nY_i\ge x_k+\sum_{j\ne k}a_j'\ge y+\sum_{i=1}^na_i'=f^*$ on $A_k$.

\paragraph{Step 4: the rest of the tail.}
Let $K_i$ be the distribution of $Q_i(V)-a_i'$ for $V\sim U(\oointerval{\bar\beta-\beta_i}{1-\beta_i})$. It remains to find $W_i\sim K_i$ ($i=1,\dots,n$) with $\sum_{i=1}^nW_i=y$ almost surely: setting $Y_i\defeq a_i'+W_i$ on $(\bigcup_{k=1}^nA_k)^c$ then yields $Y_i\sim G_i$ for all $i$ and $\sum_{i=1}^nY_i=f^*$ on $(\bigcup_{k=1}^nA_k)^c$.

By~\eqref{eq:first} and~\eqref{eq:f}, each $K_i$ is supported on $[0,y]$ and the sum of their means is $f^*-\sum_{i=1}^na_i'=y$. By~\eqref{eq:betabar}, for large $n$ we have $\bar\beta<\frac38c\eps$; since $G_i(\ocinterval{5\eps/8}\eps)\ge\frac38c\eps>\beta_i$ and $a_i'\le\eps/8$, it follows that $a_i'+x'\le\frac58\eps<Q_i((1-\beta_i)^-)$ for every $0\le x<x'\le\eps/2$. Using $1-\bar\beta\ge\frac12$, $a_i'\ge0$, and the monotonicity of $\kappa_i$, we deduce from~(A), (B), and~(C) that
\begin{equation}\label{eq:K}
K_i(\ocinterval{x}{x'})\ge c\,(x'-x)\ \text{ for }0\le x<x'\le\tfrac\eps2,\qquad
K_i(\ocinterval{x}{x'})\le2\kappa_i(x)(x'-x)\ \text{ for }x_0\le x<x',
\end{equation}
together with $\int_{\oointerval x{+\infty}}w\,K_i(dw)\le2\omega(x)$ for all $x\ge0$; in particular, the mean of each $K_i$ is at most $M\defeq2\omega(0)$.

Set $L\defeq\delta n$, so that $x_0\le L<\eta n\le y$ for large $n$. Let $\lambda_i\defeq K_i(\ocinterval Ly)$ and $\Lambda\defeq\sum_{i=1}^n\lambda_i$. Since $\lambda_i\le2\overline G_i(L)$, inequality~\eqref{eq:tail} yields, for large $n$,
\begin{equation}\label{eq:Lambda}
\Lambda\le2n\cdot\frac{2\,\omega(L)}L=\frac{4\,\omega(\delta n)}\delta,
\end{equation}
which tends to $0$ as $n\to+\infty$. In particular $\Lambda<1$ for large $n$.

\emph{Isolating a single excess in $\ocinterval Ly$.} Let $E_1,\dots,E_n$ be disjoint events with $\PP(E_i)=\lambda_i$. On $E_i$ (when $\lambda_i>0$), let $W_i$ follow the conditional distribution of $K_i$ on $\ocinterval Ly$, and put $z\defeq y-W_i\in\cointerval0{y-L}$. Since $K_i$ has no atom at $y>L\ge x_0$ by~\eqref{eq:K}, $\PP(z=0\mid E_i)=0$. Conditionally on $W_i$, the remaining $n-1$ variables must have the sum $z$, which can take any value in $\oointerval0{y-L}$. If $z$ is small, all of them must be small, and we use uniform distributions near $0$. If $z$ is larger, we use distributions between a uniform distribution and the truncated $K_j$. In both cases, the total mass used must leave at least half of $K_j$ on $[0,L]$, as shown in~\eqref{eq:rest}. The two regimes are the following.
\begin{enumerate}
\item[(i)] \emph{Small remaining sum ($0<z\le(n-1)\eps/3$).} Draw $W_j$ ($j\ne i$) with common marginal $U\big(\big[\frac z{2(n-1)},\frac{3z}{2(n-1)}\big]\big)\subset[0,\frac\eps2]$ and constant sum $z$. This is possible for $n\ge3$, because identical uniform distributions are completely mixable~\cite{RU2002}.
\item[(ii)] \emph{Moderate remaining sum ($z>(n-1)\eps/3$).} Fix a constant $\rho\ge\max(\eps,2M)$ (depending only on $c$, $\eps$, and $\omega$) such that $2\omega(\rho)\le\delta/2$. Let $K_j^\rho$ be the conditional distribution of $K_j$ on $[0,\rho]$. By Markov's inequality, $K_j([0,\rho])\ge1-M/\rho\ge\frac12$. For $n\ge2M/\delta$,
\[
\sum_{j\ne i}\int_0^\rho w\,K_j^\rho(dw)\ge\sum_{j\ne i}\int_0^\rho w\,K_j(dw)\ge y-M-2n\,\omega(\rho)\ge y-M-\frac{\delta n}2\ge y-L>z.
\]
For $p\in[0,1]$, define $P_j(p)\defeq(1-p)\,U([0,\frac\eps2])+p\,K_j^\rho$. The sum of the means of $P_j(p)$ over $j\ne i$ is affine in $p$; it equals $(n-1)\frac\eps4<z$ at $p=0$ and exceeds $z$ at $p=1$. Hence there is a unique $p=p(z)\in\oointerval01$ (depending continuously on $z$) for which this sum equals $z$. Because $c\le1/\eps<2/\eps$ and $K_j^\rho\ge K_j(\,\cdot\cap[0,\rho])$, each $P_j(p)$ is supported on $[0,\rho]$ and satisfies $P_j(p)\ge\frac{c\eps}2\,U([0,\frac\eps2])$ by~\eqref{eq:K}. For large $n$, Lemma~\ref{lem:mix} applied to the $n-1$ distributions $P_j(p)$ ($j\ne i$) with $R=\rho$, $H=\frac\eps2$, and $q=\frac{c\eps}2$ yields $W_j\sim P_j(p)$ ($j\ne i$) with constant sum $z$, and by the same measurable selection as in Lemma~\ref{lem:mix} the coupling can be chosen as a measurable function of $z$.
\end{enumerate}

\emph{Coupling the residual core on $[0,L]$.} Define the sub-probability measure $C_j(B)\defeq\PP\big(W_j\in B,\,\bigcup_{i\ne j}E_i\big)$. For large $n$, $L=\delta n\ge\rho$, so $C_j$ is supported on $[0,L]$ and has total mass $\Lambda-\lambda_j$. In regime~(i), given $z$, each $W_j$ has density $\frac{n-1}z$ on $\big[\frac z{2(n-1)},\frac{3z}{2(n-1)}\big]\subset[0,\frac\eps2]$; equivalently, at a fixed $w\in\oointerval0{\eps/2}$, $z$ ranges over $[\frac23(n-1)w,2(n-1)w]$. By~\eqref{eq:K}, the sub-distribution of $z=y-W_i$ on $E_i$ has density bounded above by $2\kappa_i(L)\le2\,\omega(L)/L^2$. Summing over $i\ne j$, the contribution of regime~(i) to the density of $C_j$ on $[0,\frac\eps2]$ is at most
\[
n\cdot\frac{2\,\omega(L)}{L^2}\int_{\frac23(n-1)w}^{2(n-1)w}\frac{n-1}z\,dz
=\frac{2n(n-1)\log3}{\delta^2n^2}\,\omega(\delta n)\le\frac{3\,\omega(\delta n)}{\delta^2}.
\]
In regime~(ii), $P_j(p)\le U([0,\frac\eps2])+2K_j$ because $K_j([0,\rho])\ge\frac12$, so integrating over $\bigcup_{i\ne j}E_i$ contributes at most $\Lambda\big(U([0,\frac\eps2])+2K_j\big)$ to $C_j$. Consequently, the measure $K_j^\circ\defeq K_j(\,\cdot\cap[0,L])-C_j$ on $[0,L]$ satisfies
\begin{equation}\label{eq:rest}
K_j^\circ\ge(1-2\Lambda)K_j-\Big(\frac{3\,\omega(\delta n)}{\delta^2}+\frac{2\Lambda}\eps\Big)\ind{[0,\eps/2]}(w)\,dw\ge\frac12K_j
\end{equation}
for large $n$, since $K_j\ge c\,dw$ on $[0,\frac\eps2]$ while $\Lambda$ and $\omega(\delta n)$ vanish as $n\to+\infty$.

In particular, $K_j^\circ$ is a nonnegative measure on $[0,L]$ of total mass $(1-\lambda_j)-(\Lambda-\lambda_j)=1-\Lambda$. Set $\widetilde K_j\defeq K_j^\circ/(1-\Lambda)$. Since $K_j=K_j(\,\cdot\cap\ocinterval Ly)+C_j+(1-\Lambda)\widetilde K_j$ and the first two terms form the sub-distribution of $W_j$ on $\bigcup_{i=1}^nE_i$ (where $\sum_{j=1}^nW_j=y$ and $\PP(\bigcup_{i=1}^nE_i)=\Lambda$), the sum of the means of $\widetilde K_1,\dots,\widetilde K_n$ equals
\[
\frac1{1-\Lambda}\Big(y-\EE\Big[\Big(\sum_{j=1}^nW_j\Big)\ind{\bigcup_{i=1}^nE_i}\Big]\Big)=y.
\]
Moreover, each $\widetilde K_j$ is supported on $[0,L]$ and satisfies $\widetilde K_j\ge K_j^\circ\ge\frac12K_j\ge\frac{c\eps}4\,U([0,\frac\eps2])$. We now apply Lemma~\ref{lem:mix} to $\widetilde K_1,\dots,\widetilde K_n$ with $R=L=\delta n$, $H=\frac\eps2$, and $q=\frac{c\eps}4$. Using $c\eps\le1$ and $\delta=c\eps^2/1008$, the threshold~\eqref{eq:N} reads
\[
\Big(\frac{72\,\delta n}\eps+2\Big)\Big(\frac6{c\eps}+1\Big)\le\Big(\frac{72\,\delta n}\eps+2\Big)\frac7{c\eps}=\frac n2+\frac{14}{c\eps},
\]
which is at most $n$ for all $n\ge28/(c\eps)$. Thus Lemma~\ref{lem:mix} provides, on $(\bigcup_{i=1}^nE_i)^c$, random variables $W_j\sim\widetilde K_j$ ($j=1,\dots,n$) whose sum is almost surely constant and equal to $y$. Together with the construction on $\bigcup_{i=1}^nE_i$, this yields $W_j\sim K_j$ for all $j$ and $\sum_{j=1}^nW_j=y$ almost surely.

Combining Steps~3 and~4 produces $Y_i\sim G_i$ with $\sum_{i=1}^nY_i\ge f^*$ almost surely, completing the proof.
\end{proof}

\section{Proof of the statement in Example~\ref{ex:gap}}\label{sec:gap}

The notation is that of Example~\ref{ex:gap}.

\emph{Step 1: locating the minimizer.} Pick $v_1\in\oointerval{p_0}1$ such that $Q(v_1)>2m$ (possible since $Q(v)\to+\infty$ as $v\uparrow1$), and set $v_0\defeq(1+v_1)/2$. Let $\boldsymbol{\beta}\in\Delta_n^\circ$ with $\bar\beta\ge p_0$.
\begin{itemize}
\item If $\bar\beta\ge v_0$, at most $1/(v_0-v_1)$ indices satisfy $\beta_i>v_0-v_1$. For every other index $i$, $\bar\beta-\beta_i\ge v_1$, so monotonicity of $Q$ gives $\frac1{1-\bar\beta}\int_{\bar\beta-\beta_i}^{1-\beta_i}Q(v)\,dv\ge Q(v_1)>2m$, whence $f(\boldsymbol{\beta})>(n-1/(v_0-v_1))2m>nm=f(\mathbf{0})$ for large $n$.
\item If $p_0\le\bar\beta<v_0$, put $u_i\defeq\max(\bar\beta-\beta_i,p_0)\in[p_0,\bar\beta]$. Since $Q$ vanishes on $\oointerval0{p_0}$ and is nondecreasing, the average of $Q$ on $\oointerval{u_i}1$ is at least its average on $\oointerval{p_0}1$, which is $m/(1-p_0)$. Because $1-u_i\ge1-\bar\beta>1-v_0$, we have $\int_{\bar\beta-\beta_i}^1Q(v)\,dv\ge\frac{1-\bar\beta}{1-p_0}\,m$ for every $i$. Using $Q\le A+Q\ind{\{Q>A\}}$ as in~\eqref{eq:parts}, we obtain
\[
f(\boldsymbol{\beta})\ge\frac{nm}{1-p_0}-\frac{A+n\int_{\oointerval A{+\infty}}w\,G(dw)}{1-v_0},
\]
which exceeds $nm=f(\mathbf{0})$ for all large $n$ once $A$ is chosen so that $\int_{\oointerval A{+\infty}}w\,G(dw)<\frac{p_0(1-v_0)}{2(1-p_0)}m$.
\end{itemize}
Hence, for large $n$, every minimizer of $f$ satisfies $\bar\beta<p_0$. On $\{\bar\beta<p_0\}$, $Q$ vanishes on $\oointerval0{\bar\beta-\beta_i}$, so $f(\boldsymbol{\beta})=\frac1{1-\bar\beta}\sum_{i=1}^n\psi(\beta_i)$ with $\psi(t)\defeq\int_0^{1-t}Q(v)\,dv$. Since $\psi'(t)=-Q(1-t)$ is nondecreasing, $\psi$ is convex on $[0,1]$, and Jensen's inequality gives $f(\boldsymbol{\beta})\ge f(\bar\beta/n,\dots,\bar\beta/n)$. For $b\in\oointerval0{p_0/n}$,
\[
(1-nb)\big(f(b,\dots,b)-nm\big)=nb\Big(nm-\frac1b\int_{1-b}^1Q(v)\,dv\Big)<0
\]
for sufficiently small $b>0$ because $Q(v)\to+\infty$ as $v\uparrow1$. Thus the global minimum of $f$ is attained at a symmetric vector $\boldsymbol{\beta}^*=(b^*,\dots,b^*)$ with $0<nb^*<p_0$.

\emph{Step 2: impossibility of attainment.} Since $(n-1)b^*<p_0$, we have $Q((n-1)b^*)=0$, while $1-b^*>1-p_0/n>p_0$ for $n$ large enough, and $1-b^*$ is a continuity point of $Q$. Setting the derivative of $b\mapsto\frac{n}{1-nb}\int_0^{1-b}Q(v)\,dv$ to zero at $b^*$ yields $s\defeq f(\boldsymbol{\beta}^*)=Q(1-b^*)>1$. If the convolution bound were attained, Lemma~\ref{lem:upper} would supply a coupling $(Y_1,\dots,Y_n)$ of $G$ and an event $D$ of probability $nb^*$ such that on $D^c$ we have $\sum_{i=1}^nY_i=s$ almost surely and each $Y_i$ conditionally on $D^c$ has the distribution of $Q(U)$ with $U\sim U(\oointerval{(n-1)b^*}{1-b^*})$. Because $G$ has a positive density on $\cointerval1{+\infty}$ and $\max(1,s-1)<s$, the event $\{Y_1\in\oointerval{\max(1,s-1)}{s}\}\cap D^c$ has positive probability. On this event,
\[
\sum_{j=2}^nY_j=s-Y_1\in\oointerval01,
\]
which is impossible because every $Y_j$ takes values in $\{0\}\cup\cointerval1{+\infty}$ almost surely.

\section{Numerical comparison with the rearrangement algorithm}\label{sec:numerics}

Figure~\ref{fig:example} illustrates Theorem~\ref{thm:main} on a homogeneous portfolio of up to $n=1000$ risks with $a_i=0$ and a strongly non-monotone, infinite-variance tail excess distribution $G$. Specifically, $G$ is a four-component mixture consisting of an exponential distribution with mean $1/2$ (weight $0.1$), two gamma distributions with shape parameter $100$ and means $3$ (weight $0.6$) and $8$ (weight $0.15$), and a heavy-tailed Burr-type component with survival function $1/(1+(x/3)^{3/2})$ (weight $0.15$). The density exhibits two sharp modes around $3$ and $8$, while the survival function of the heavy-tailed component decays like $(x/3)^{-3/2}$, so the variance is infinite; nonetheless, all conditions of Theorem~\ref{thm:main} are satisfied.

The solid curve in the right panel is the right-hand side of~\eqref{eq:main} divided by $n$, computed with a symmetric vector $\boldsymbol\beta$. The dashed line is $\ES_\alpha(X_1)$. The markers are lower bounds for the worst case, obtained with the rearrangement algorithm~\cite{EPR2013}. For $n\le6$ and for $n=10$, we rearranged blocks of columns, because the plain algorithm can stop at a local optimum. At $n=4$ and $n=5$, the plain algorithm stops $0.5\,\%$ and $1.2\,\%$ below the curve. With blocks and a grid of $80\,000$ points, the gap is $0.001\,\%$ at $n=4$ and $0.003\,\%$ at $n=5$. For every $n$ that we tested, the gap decreases when the grid is refined. For $n=50$, for example, an increase of the grid from $20\,000$ to $100\,000$ points reduces it from $0.0050$ to $0.0010$. The numerical results are therefore compatible with equality for every $n$ in the figure, but equality is proved only for $n\ge N$. The curve has a kink between $n=4$ and $n=5$ because the minimizer jumps from $b\approx0.21$ to $b\approx0.0095$. The sum of the Expected Shortfalls exceeds the worst-case $\VaR_\alpha$ by $9\,\%$ at $n=6$ and by $2\,\%$ at $n=100$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[illustration, name=left, width=6.6cm, height=6.6cm, title={density of $G$}, xlabel={excess $x$}, xmin=0, xmax=14, ymin=0, ymax=0.92]
\addplot[black, series] coordinates {(0,0.2000) (0.25,0.1420) (0.5,0.1004) (0.75,0.0743) (1,0.0575) (1.25,0.0465) (1.5,0.0389) (1.75,0.0335) (2,0.0302) (2.05,0.0306) (2.1,0.0319) (2.15,0.0349) (2.2,0.0407) (2.25,0.0506) (2.3,0.0664) (2.35,0.0898) (2.4,0.1229) (2.45,0.1672) (2.5,0.2234) (2.55,0.2912) (2.6,0.3689) (2.65,0.4532) (2.7,0.5398) (2.75,0.6232) (2.8,0.6977) (2.85,0.7578) (2.9,0.7991) (2.95,0.8190) (3,0.8165) (3.05,0.7923) (3.1,0.7492) (3.15,0.6909) (3.2,0.6220) (3.25,0.5471) (3.3,0.4707) (3.35,0.3964) (3.4,0.3274) (3.45,0.2654) (3.5,0.2115) (3.55,0.1661) (3.6,0.1289) (3.65,0.0991) (3.7,0.0759) (3.75,0.0582) (3.8,0.0449) (3.85,0.0352) (3.9,0.0282) (3.95,0.0232) (4,0.0197) (4.25,0.0130) (4.5,0.0115) (4.75,0.0106) (5,0.0098) (5.25,0.0091) (5.5,0.0086) (5.67,0.0085) (5.83,0.0087) (6,0.0095) (6.17,0.0112) (6.33,0.0141) (6.5,0.0186) (6.67,0.0248) (6.83,0.0326) (7,0.0419) (7.17,0.0518) (7.33,0.0615) (7.5,0.0699) (7.67,0.0760) (7.83,0.0791) (8,0.0790) (8.17,0.0758) (8.33,0.0699) (8.5,0.0621) (8.67,0.0533) (8.83,0.0443) (9,0.0357) (9.17,0.0280) (9.33,0.0215) (9.5,0.0162) (9.67,0.0121) (9.83,0.0090) (10,0.0068) (10.2,0.0052) (10.3,0.0042) (10.5,0.0034) (10.7,0.0030) (10.8,0.0026) (11,0.0024) (11.5,0.0021) (12,0.0019) (12.5,0.0017) (13,0.0016) (13.5,0.0014) (14,0.0013)};
\end{axis}
\begin{axis}[illustration, at={(left.outer east)}, anchor=outer west, xshift=2mm, width=8.9cm, height=6.6cm, title={worst case per risk}, xlabel={number $n$ of risks}, xmode=log, xmin=1.8, xmax=1100, ymin=2.9, ymax=4.25, legend style={at={(0.98,0.05)}, anchor=south east, fill=white, font=\footnotesize}]
\addplot[reference] coordinates {(1.8,4.1383) (1100,4.1383)};
\addplot[seriesone, series] coordinates {(2,3.0212) (3,3.2029) (4,3.4023) (5,3.7816) (6,3.8128) (7,3.8373) (8,3.8571) (10,3.8873) (12,3.9097) (15,3.9344) (20,3.9623) (30,3.9953) (40,4.0148) (50,4.0280) (70,4.0453) (100,4.0607) (150,4.0751) (200,4.0836) (300,4.0937) (500,4.1038) (700,4.1092) (1000,4.1140)};
\addplot[seriestwo, only marks, mark=*, mark size=1.9pt] coordinates {(2,3.0212) (3,3.2028) (4,3.4022) (5,3.7815) (6,3.8127) (7,3.8371) (8,3.8569) (10,3.8871) (15,3.9341) (20,3.9619) (30,3.9947) (50,4.0270) (100,4.0587)};
\legend{Expected Shortfall, convolution bound, best dependence found}
\end{axis}
\end{tikzpicture}
\caption{Left: density of the tail excess distribution $G$, with two modes and an infinite variance. Right: convolution bound per risk (upper bound for the worst case) and rearrangement algorithm (lower bound), as functions of the portfolio size $n$.}\label{fig:example}
\end{figure}

Table~\ref{tab:hetero} considers a heterogeneous portfolio. Half of the risks have the tail excess distribution $G$ of Figure~\ref{fig:example}, and the other half have a mixture of an exponential distribution with mean $1/2$ (weight $0.1$), a gamma distribution with shape parameter $100$ and mean $5$ (weight $0.7$), and a component with survival function $1/(1+(x/4)^{9/5})$ (weight $0.2$). Both distributions have an infinite variance. The two groups receive different values of $\beta_i$ at the minimizer of $f$, so the bound does not reduce to the homogeneous formula. The rearrangement algorithm reaches the bound up to a relative gap of $2.5\cdot10^{-4}$. From $n=10$ on, the gap is proportional to $n$. It comes from the discretization of the distributions with $100\,000$ points.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rcccccc@{}}
\toprule
& \multicolumn{4}{c}{value per risk} & \multicolumn{2}{c}{minimizer of $f$}\\
\cmidrule(lr){2-5}\cmidrule(l){6-7}
$n$ & bound~\eqref{eq:main} & rearrangement & relative gap & mean $\ES_\alpha$ & $n\beta_{(1)}$ & $n\beta_{(2)}$\\
\midrule
$4$ & $4.2076$ & $4.2075$ & $2.9\cdot10^{-5}$ & $4.5530$ & $0.0445$ & $0.0601$\\
$6$ & $4.2864$ & $4.2862$ & $3.3\cdot10^{-5}$ & $4.5530$ & $0.0364$ & $0.0434$\\
$10$ & $4.3603$ & $4.3601$ & $5.1\cdot10^{-5}$ & $4.5530$ & $0.0278$ & $0.0282$\\
$20$ & $4.4277$ & $4.4273$ & $1.0\cdot10^{-4}$ & $4.5530$ & $0.0191$ & $0.0156$\\
$50$ & $4.4808$ & $4.4797$ & $2.5\cdot10^{-4}$ & $4.5530$ & $0.0118$ & $0.0073$\\
\bottomrule
\end{tabular}
\caption{Heterogeneous portfolio with $n/2$ risks of each of two types, with $a_i=0$, infinite variances (tail indices $3/2$ and $9/5$), and nonmonotone tail densities. The columns $n\beta_{(1)}$ and $n\beta_{(2)}$ give $n\beta_i$ for the risks of the first and of the second type.}\label{tab:hetero}
\end{table}

\section*{Declarations}

\paragraph{Code and data availability.} No data were used. The manuscript source and the programs \texttt{check\_var.py} (checking the densities in Lemma~\ref{lem:mix} and the coupling in Lemma~\ref{lem:range} for random distributions, and comparing the bound with the rearrangement algorithm), \texttt{make\_figure.py} and \texttt{make\_figure\_density.py} (computing the curves in Figure~\ref{fig:example} and the markers of the plain algorithm), \texttt{block\_rearrange.py} (computing the markers for $n\le6$ and $n=10$), and \texttt{heterogeneous.py} (computing Table~\ref{tab:hetero}) are available in the folder \texttt{verification} at \url{https://github.com/AdrienPortier/worst-case-var-large-portfolios}. The proofs do not depend on them.

\paragraph{Funding.} This work received no external funding.

\paragraph{Use of AI tools.} This paper was written with extensive help from an AI assistant (Claude Opus 5.5), for the proofs, the programs, and the text. It has not been peer reviewed. The author is responsible for its content.

\end{document}